\documentclass[11pt,a4paper,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,enumitem,multirow}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,fit,shapes.geometric}
\definecolor{internalred}{HTML}{A81824}
\definecolor{citeblue}{HTML}{003EA8}
\definecolor{linkgreen}{HTML}{00684A}
\usepackage[colorlinks=true,linkcolor=internalred,citecolor=citeblue,urlcolor=linkgreen,
            bookmarksdepth=2,bookmarksnumbered=true,pdflang={en}]{hyperref}
\usepackage[nameinlink,capitalize,noabbrev]{cleveref}
\setlist[enumerate]{leftmargin=7mm,itemsep=2pt,topsep=3pt}
\setlist[itemize]{leftmargin=6mm,itemsep=2pt,topsep=3pt}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\newtheorem{main}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}\newtheorem{example}[lemma]{Example}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\FF}{\mathbb F}

\tikzset{nd/.style={draw,rounded corners=2pt,align=center,inner sep=4pt,text width=35mm,minimum height=11mm,font=\footnotesize},mainnode/.style={nd,thick,fill=gray!10},ext/.style={nd,dashed,draw=citeblue},arr/.style={-{Stealth[length=4pt]}}}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={The minimum degree of character indicators on arbitrary sets of primes}}
\begin{document}
\title[Minimum degree of character indicators]{The minimum degree of character indicators on arbitrary sets of primes}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}
\begin{abstract}
For a fixed exponent character we ask for one rational polynomial
giving its Teichm\"uller values to precision $s$ on all residue
classes at a prescribed set of primes. Over prime fields, for a nonempty finite set
the minimum degree is $a+d(s-1)$. For every infinite set we give
an exact formula using only its least prime. Other primes can
still affect the coefficients. This answers Problem 8.2.9 of
Harvey's point-counting notes. For the quadratic character over all
odd primes we obtain $8s/3+O(\log(2s))$. We prove logarithmic
fluctuations in both directions. The constructions use ordinary
differences, projection onto a character and the Chinese remainder
theorem. For unramified extensions of arbitrary prescribed
residue degrees we give exact minimum-degree algorithms in
both cases. For an infinite set with fixed residue degree,
or more generally when the first prime has minimal residue
degree, the first prime alone determines the minimum degree
at every precision. Without this ordering hypothesis we prove
eventual dominance by the smallest residue cardinality and give
a counterexample at low precision. When several residue degrees
are imposed at the same prime, we give a simultaneous algorithm
and prove an unbounded gap over the largest separate minimum.
\end{abstract}
\maketitle
\tableofcontents
\section{What changes when the set of primes is infinite?}
Fix integers $1\le a<d$, a precision $s\ge1$, and a nonempty
set $\mathcal P$ of primes congruent to one modulo $d$.
At a prime $p$ in this set write $L=p-1$, $u=L/d$, $q_p=au$,
and let $v_p$ denote the valuation with $v_p(p)=1$ and
$v_p(0)=+\infty$. Denote by $\mu_e$ the group of $e$th roots
of unity in $\ZZ_p$ when $e\mid L$. Each nonzero residue has a
unique lift to $\mu_L$ by simple-root lifting. Write $\xi_p(\beta)$
for this lift of $\bar\beta^{q_p}$ and put $\xi_p(\beta)=0$ for
$\beta\in p\ZZ_p$. Seek a single $P\in\QQ[T]$ satisfying
\begin{equation}\label{unif}
 P(\beta^u)\equiv \xi_p(\beta)\pmod {p^s}
 \qquad (\beta\in\ZZ_p,\ p\in\mathcal P).
\end{equation}
We allow pointwise congruences even for rational coefficients
with denominators. Our constructions have coefficients integral
at the tested primes, so also define functions on the residue rings.

For $k\ge0$ define
\[
 n_p(k)=q_p+Lk,\qquad
 g_k=-\binom{k+s-1+a/d}{s-1},\qquad
 A_p(k)=n_p(k)+v_p(n_p(k)!)+v_p(g_k).
\]
Here $\binom{x}{j}=\prod_{i=0}^{j-1}(x-i)/j!$ is integral for
$x\in\ZZ_p$ by continuity from nonnegative integers. Put
$K_p=\max(\{-1\}\cup\{k\ge0:A_p(k)<s\})$. This is a finite test
since $A_p(k)\ge n_p(k)$.
\begin{main}[Minimum degree]\label{class}
Put $p_0=\min\mathcal P$. The least degree in \eqref{unif} is
\[
 \boxed{\begin{cases}
 a+d(s-1)&\text{if $\mathcal P$ is finite},\\
 a+d(s+K_{p_0})&\text{if $\mathcal P$ is infinite}.
 \end{cases}}
\]
An integer polynomial suffices in the first case. In the second
case only primes dividing $d$ need occur in denominators.
\end{main}
\noindent\textit{Proof.} The finite case is proved in Section~\ref{finite}. For infinite sets, Section~\ref{uniform} constructs a common polynomial and Section~\ref{dom} reduces the minimum to the first prime.

Harvey's Problem 8.2.9 \cite[p.~49]{Notes} takes $d=2$, $a=1$
and all odd primes. The quadratic lift on units is the ordinary
Legendre symbol. Hence the answer is $1+2(s+K_3)$. For $s=8$
the minimum is $21$ for all odd primes together, but $15$ on
every nonempty finite set of them. Indeed $n_3(2)=5$,
$v_3(5!)=1$ and $v_3\binom{19/2}{7}=1$, so $A_3(2)=7$.
For $k\ge3$ already $n_3(k)+v_3(n_3(k)!)\ge9$.
Hence $K_3=2$, giving $1+2(8+2)=21$. Here and throughout this specialization we include $p=3$. Corollary 8.2.5 of \cite{Notes}
treats the large primes. The question on p.~49 concerns a single
polynomial, including at zero. The role of the small primes in
a related point-counting method is discussed in \cite[Theorem 3.1]{Harvey}.

Wilson \cite{Wilson} gives the upper bound $s(p-1)$ for arbitrary
period-$p$ functions modulo $p^s$ in the original variable
$\beta$. Here a nontrivial character has exact degree
$q_p+(s-1)(p-1)$ in $\beta$ on a single prime. The infinite case
adds a rational Taylor constraint. We make no claim of priority
for periodic interpolation. For the related unit problem see
the discussion of van Hamme in \cite[Section 4]{Conrad}.

Section~\ref{unram} treats a further version over unramified
extensions, allowing also residue characteristic two. There,
even the finite-set formula can change. Theorem~\ref{unramthm}
uses the local factorial and descends the resulting optimisers
by a trace-one weight. Corollary~\ref{eventual} gives asymptotics
uniform in the residue degrees. Theorem~\ref{fixed} reduces the
degree problem on infinite sets to the primes where the residue
degree attains a new strict minimum. In particular a single
local index suffices for a fixed residue degree $f$.

\section{Proof strategy and dependencies}
\begin{center}
\begin{tikzpicture}
\node[nd] (f) at (0,0) {Period and shift\\Section~\ref{finite}};
\node[nd] (t) at (4.6,0) {Taylor expansion\\Section~\ref{uniform}};
\node[nd] (n) at (9.2,0) {Newton projection\\Section~\ref{uniform}};
\node[mainnode] (a) at (0,-1.65) {Minimum degree\\Theorem~\ref{class}};
\node[nd] (d) at (4.6,-1.65) {Least prime\\Section~\ref{dom}};
\node[nd] (b) at (9.2,-1.65) {Exact valuations\\Section~\ref{dom}};
\draw[arr](t)--(n);\draw[arr](n)--(b);\draw[arr](b)--(d);
\draw[arr](d)--(a);\draw[arr](f)--(a);
\node[nd] (u) at (0,-3.35) {Digit ordering\\Lemma~\ref{ordext}};
\node[mainnode] (e) at (4.6,-3.35) {Unramified case\\Theorem~\ref{unramthm}};
\node[nd] (g) at (9.2,-3.35) {Trace descent\\Lemma~\ref{descent}};
\draw[arr](u)--(e);\draw[arr](g)--(e);
\node[nd] (y) at (0,-5.05) {Local degree bounds\\Corollary~\ref{eventual}};
\node[mainnode] (h) at (4.6,-5.05) {Ordered degrees\\Theorem~\ref{fixed}};
\draw[arr](e)--(h);\draw[arr](u)--(y);\draw[arr](y)--(h);
\end{tikzpicture}
\end{center}
Heavy boxes mark conclusions. The arrows run from inputs to conclusions. The unit calculation in Section~\ref{proof} supplies a factorial
estimate used again below. It also specifies what happens when
the zero residue is omitted at one prime.

\section{One prime on units}\label{units}
For $p\in\mathcal P$, a polynomial $P\in\ZZ_p[T]$ is required
to satisfy
\begin{equation}\label{goal}
    P(\zeta u)\equiv\zeta^a\pmod {p^s}
    \qquad(\zeta\in\mu_d,\quad u\in1+p\ZZ_p).
\end{equation}
What is the smallest possible degree? Put
\[
 B_n=n+\sum_{i=0}^{n-1}v_p(a+di),\qquad
 N=\max\{n\ge0:B_n<s\}.
\]
Empty sums are zero. The sequence is strictly increasing and
$0\le N\le s-1$.

\begin{main}[Least degree]\label{least}
The least degree in \eqref{goal} is $a+dN$. A polynomial attaining
it has the form $T^a Q(T^d)$. The same minimum holds if one also
requires $P(t)\equiv0\bmod p^s$ whenever $v_p(t)\ge b$ for a
positive integer $b$ satisfying $ab\ge s$.
\end{main}
The proof is given in Section~\ref{proof}. For $a=1,d=2$ and
$p=3$ the first values of $B_n$ are $0,1,3,4,5,8$.
For example, degree nine suffices at precision eight, instead of
the degree fifteen supplied by a direct Taylor truncation.

\section{Exact forward differences}\label{proof}
Put $\alpha=-a/d$ in $\ZZ_p$ and $f(x)=(1+px)^\alpha$ for
$x\in\ZZ_p$. We use the binomial series. Its coefficients
$\binom{\alpha}{j}$ are integral by approximating $\alpha$ by
nonnegative integers, and its values are continuous. The usual
exponent rules follow by the same approximation. For a function
$g$ write $\Delta g(x)=g(x+1)-g(x)$.

\begin{lemma}\label{diff}
For every $n\ge0$ one has $v_p(\Delta^n f(0))=B_n$.
\end{lemma}
\begin{proof}
The case $n=0$ is immediate. In characteristic zero, applying the
$n$th difference to $\exp(xz)$ at $x=0$ gives $(\exp z-1)^n$.
Thus the difference of $x^j$ at zero is
$j![z^j](\exp z-1)^n$. Insert the binomial series term by term,
which is valid since the difference is a finite sum of evaluations.
Terms below $n$ vanish. The term at $n$ equals
\[
                    p^n\prod_{i=0}^{n-1}(\alpha-i).
\]
For $j=n+h$ with $h>0$ the ratio to that term is
\[
            p^h\prod_{i=n}^{n+h-1}(\alpha-i)
                 [z^{n+h}](\exp z-1)^n .
\]
Each monomial in the coefficient extraction has denominator
$\prod_{i=1}^n r_i!$ with $r_i\ge1$ and $\sum r_i=n+h$.
Counting the multiples of each power of $p$ gives
$v_p(r!)=(r-s_p(r))/(p-1)$, where $s_p(r)$ is the sum of the
base-$p$ digits. This follows by summing $\lfloor r/p^j\rfloor$
over $j\ge1$ after writing out the digits. Hence the denominator
valuation is at most $h/(p-1)$. The ratio has valuation at least
$h-h/(p-1)>0$. These bounds tend to infinity. The initial term
therefore determines the valuation, which is exactly $B_n$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{least}]
Averaging $P(\zeta T)\zeta^{-a}$ over $\mu_d$ preserves
\eqref{goal} and does not increase degree. It retains precisely
the exponents congruent to $a$ modulo $d$, so the averaged
polynomial has the form $T^a Q(T^d)$. The map $u\mapsto u^d$
is a bijection on $1+p\ZZ_p$ by simple-root lifting at one.
Consequently $Q(1+px)$ must agree with $f(x)$ modulo $p^s$
for every $x\in\ZZ_p$. Its $N$th difference at zero is nonzero
modulo $p^s$ by Lemma~\ref{diff}. A polynomial of smaller degree
in $x$ would have identically zero $N$th difference.

Conversely, define
\[
 Q(Y)=\sum_{n=0}^N \frac{\Delta^n f(0)}{p^n n!}
                       \prod_{j=0}^{n-1}(Y-1-pj).
\]
The scalar multiplying each product is integral because
$\prod_{i<n}(\alpha-i)/n!=\binom{\alpha}{n}\in\ZZ_p$ and the
lemma gives exactly the valuation of the leading difference term.
At every integer $x\ge0$ the identity
$f(x)=\sum_{n=0}^x\binom xn\Delta^n f(0)$ follows by expanding
$(1+\Delta)^x$. All terms after $N$ are divisible by $p^s$.
Thus $Q(1+px)$ has the required values, first at nonnegative
integers and then on their closure $\ZZ_p$. Finally
$T^a Q(T^d)$ vanishes to the required precision on $p^b\ZZ_p$
when $ab\ge s$.
\end{proof}
\section{A finite set of primes}\label{finite}
\begin{proof}[Proof of the finite case of Theorem~\ref{class}]
Fix $p$ and abbreviate $q=q_p$. The function $f=\xi_p$ on
integers has period $p$ and sum zero over a period, since
$0<q<L$ and the unit lifts form a cyclic group. Write $E$
for shift by one, so $E=1+\Delta$. On functions of period $p$
with zero sum,
\[
 0=\sum_{i=0}^{p-1} E^i
   =\sum_{j=0}^{L}\binom p{j+1}\Delta^j,\qquad
 \Delta^L=-p V(\Delta),\quad V\in\ZZ[X],\quad V(0)=1 .
\]
Differences preserve this space. Modulo $p$, $f(x)=x^q$, so
$\Delta^q f$ is constant $q!$ modulo $p$. With $M=(s-1)L+q$,
\[
 \Delta^M f\equiv(-p)^{s-1}q!\pmod{p^s},\qquad
 \Delta^j f\equiv0\pmod {p^s}\quad (j>M).
\]
Thus $P(\beta^u)$ must have degree at least $M$ in $\beta$.

The Newton polynomial through order $M$ agrees with $f$ at
every nonnegative integer to precision $s$ and hence throughout
$\ZZ_p$. Its coefficients are integral. Indeed $f(x)$ is the
limit of $x^{q p^t}$ as $t$ tends to infinity, by separating
the principal unit and the root of unity. For every integral
monomial the $j$th difference at zero lies in $j!\ZZ$ by
expansion in falling factorials, so the same divisibility holds
in $\ZZ_p$ for the limit. Average the Newton polynomial under
$x\mapsto\zeta x$ with weight $\zeta^{-q}$ for $\zeta\in\mu_L$.
The target transforms by that character and only powers $q+jL$
survive. They are powers $a+jd$ of $T=x^u$. This yields the
claimed degree. Choose integer coefficients simultaneously
modulo each $p^s$ by the Chinese remainder theorem. To perform
the division by $j!$ one may first compute all lifts to precision
$s+v_p(M!)$.
\end{proof}
\section{An infinite set of primes}\label{uniform}
Assume throughout this section that $\mathcal P$ is infinite.
All local tests use only members of $\mathcal P$.
Define
\[
 U_s(Y)=\sum_{j=0}^{s-1}\binom{a/d+j-1}j(1-Y)^j,\qquad
 G(Y)=-\frac{U_s(Y)}{(1-Y)^s}=\sum_{k\ge0}g_kY^k.
\]
In fact $g_k=-\binom{k+s-1+a/d}{s-1}$. Indeed the coefficient
of $Y^k$ in $(1-Y)^{j-s}$ is $\binom{s-j+k-1}{k}$, and the
convolution in $j$ is the coefficient of $X^{s-1}$ in
$(1-X)^{-a/d}(1-X)^{-k-1}$. All $g_k$ and the coefficients
of $U_s$ are $p$-integral at the tested primes.

Use only the finite set of such primes with $q_p<s$. For each
of them compute the following rational polynomial and index.
\[
 F_p(Z)=\sum_{q_p+Lk<s}g_kp^{Lk} Z^{q_p+Lk},\qquad
 D_p=\max\{0\le n<s:v_p(\Delta^n F_p(0))<s-q_p\},
\]
where the empty maximum is $-\infty$. Set
\[
 K=\max\left(\{-1\}\cup
             \{(D_p-q_p)/L:D_p\ne-\infty\}\right).
\]
\begin{main}[Uniform construction]\label{global}
Every finite $D_p$ is congruent to $q_p$ modulo $L$ and is at
least $q_p$. The least degree in \eqref{unif} is
\[
                       \boxed{a+d(s+K)} .
\]
It is attained by
$T^a(U_s(T^d)+(1-T^d)^s H(T^d))$ with $H\in\ZZ[Y]$ of degree
at most $K$, interpreted as zero if $K=-1$. In particular the
answer to Problem 8.2.9 is $1+2(s+K)$ with $d=2$ and $a=1$.
\end{main}
\begin{proof}
\emph{Reduction on units.}
Retain just the monomials of $P$ of degree congruent to $a$
modulo $d$. This rational projection preserves \eqref{unif} at
every $p$. Indeed it is the average over $\mu_d$ used earlier.
Each $\zeta\in\mu_d$ has a $u$th root in $\mu_L$, so multiplying
the input $\beta^u$ by $\zeta$ is allowed even when $p\mid\beta$,
and multiplies the desired value by $\zeta^a$.
Write the projected polynomial as $T^a W(T^d)$.

The Taylor expansion of $W(Y)$ at one must agree through order
$s-1$ with that of $Y^{-a/d}$. Indeed take
$\beta=(1+p)^{1/L}$ in $1+p\ZZ_p$ by simple-root lifting.
Then $W(1+p)\equiv (1+p)^{-a/d}\bmod p^s$ for every tested
prime. If the first mismatch with $U_s$ occurred in degree
$j<s$, the difference would have valuation $j$ outside the
finite set of primes dividing the leading numerator or any
denominator in $W-U_s$. This contradicts the infinitude of $\mathcal P$. Hence
\[
                   W(Y)=U_s(Y)+(1-Y)^s H(Y)
\]
for a rational polynomial $H$. Conversely any integral $H$ in
this expression gives all the required unit congruences by
the binomial expansion at one, using the unique principal
$d$th root after separating the root of unity.

\emph{Necessity at zero.}
For $\beta=pz$, divide by $p^{q_p}$ and the unit
$(1-p^L z^L)^s$. When $q_p<s$ the required congruence becomes
\[
                    z^{q_p}H(p^L z^L)\equiv F_p(z)
                                      \pmod {p^{s-q_p}}.
\]
Indeed the omitted terms of the integral series $G$ vanish to
that precision. Every finite $D_p$ forces the polynomial on
the left to have degree at least $D_p$ by taking its $D_p$th
forward difference. This lower bound needs no coefficient
integrality for $H$.

\emph{Attainment at one prime.}
Write $Z^{\underline n}=\prod_{j=0}^{n-1}(Z-j)$. The truncated
Newton sum
\[
 R_p(Z)=\sum_{0\le n\le D_p}
              \frac{\Delta^n F_p(0)}{n!}\,Z^{\underline n}
\]
has the required values modulo $p^{s-q_p}$, by the finite
Newton identity and continuity. It is zero for the empty sum.
For every $j\ge q_p$ the coefficient of $Z^j$ is in
$p^{j-q_p}\ZZ_p$. To see this, a term of degree $m$ of $F_p$
has coefficient in $p^{m-q_p}\ZZ_p$ and contributes to degree
$j$ only via $j\le n\le m$. The change from powers to falling
factorials uses integers by
$Z Z^{\underline n}=Z^{\underline{n+1}}+nZ^{\underline n}$,
and the reverse change does too. Truncating between these
changes of basis preserves the claimed divisibility.

Project $R_p$ onto exponents congruent to $q_p$ modulo $L$,
averaging over $\mu_L$ with weight $\zeta^{-q_p}$. This preserves
the approximation because $F_p$ already has this symmetry.
Since $0<q_p<L$, the projection and the divisibility just
proved give $Z^{q_p}H_p(p^L Z^L)$ with $H_p\in\ZZ_p[Y]$.
Its degree in $Z$ is at most $D_p$ if that index is finite,
and at least $D_p$ by the same difference lower bound. This
proves the asserted congruence and size of the index. The
coefficients of $H_p$ can be read off by retaining the indicated
rational coefficients and dividing by $p^{Lk}$.

\emph{Assembly.}
Pad the local $H_p$ by zeros and choose every coefficient of
$H$ by the Chinese remainder theorem modulo $p^{s-q_p}$ over
the finitely many tested primes with $q_p<s$. At all larger
primes an integral $H$ gives the zero congruence directly from
the factor $\beta^{q_p}$. When $K=-1$, take $H=0$.
The polynomial $U_s$ has degree exactly $s-1$. A nonzero
correction has degree $s+\deg H$ in $Y$, so no leading
cancellation is possible. This proves both bounds.
\end{proof}

For $s=2,d=2,a=1$, $U_s(Y)=(3-Y)/2$. The only small prime is
three, and $F_3=-3Z/2$ already vanishes modulo three. The
minimum is therefore three. For $s=3$ the prime three requires
$H(0)\equiv-15/8\bmod9$, while five requires zero modulo five.
The choice $H=15$ works since $15+15/8=135/8$.
The index at three is one, so degree seven is optimal.

For clarity, the first values in the quadratic case, computed
using the differences in Theorem~\ref{global}, are
\[
\begin{array}{c|rrrrrrrrrr}
s&1&2&3&4&5&6&7&8&9&10\\\hline
\deg P_{\min}&1&3&7&9&11&15&17&21&23&27
\end{array}
\]
Here the minimum includes the constraint at zero for every odd
prime. In particular $s=8$ gives degree $21$ uniformly, whereas
the fixed-prime unit calculation at three gave degree nine.

\section{The least prime suffices at every precision}\label{dom}
Set $D_p=-\infty$ also for $q_p\ge s$. Write $J_p=-1$ when
$D_p=-\infty$ and $J_p=(D_p-q_p)/L$ otherwise.
\begin{lemma}\label{exact}
One has $J_p=K_p$. The function $A_p(k)$ is strictly increasing.
\end{lemma}
\begin{proof}
Write $n=q_p+Lk<s$. In $\Delta^n F_p(0)$ the first possible
term is $n!g_k p^{n-q_p}$. For $m=n+Lh<s$ with $h>0$, the ratio
of the contribution at $m$ to this term is
\[
 p^{m-n}\frac{m!}{n!}
 \prod_{i=1}^h\frac{n+L(s-1+i)}{n+Li}
 [z^m](\exp z-1)^n .
\]
The product is $g_{k+h}/g_k$, by the binomial quotient.
Its denominators occur at distinct positions in $m!/n!$.
As in Lemma~\ref{diff}, the last coefficient has valuation at
least $-(m-n)/L$. The ratio has strictly positive valuation.
Thus $v_p(\Delta^n F_p(0))=A_p(k)-q_p$. All possible finite
maxima $D_p$ have this shape by Theorem~\ref{global}, giving the
identity, including the empty case. Finally for $n=n_p(k)$
the same quotient with $h=1$ gives
\[
 A_p(k+1)-A_p(k)
 = L+v_p\left((n+Ls)\prod_{i=1}^{L-1}(n+i)\right)>0 .
\]
\end{proof}

\begin{proposition}\label{domp}
For any two eligible primes $p<r$ one has $K_p\ge K_r$.
\end{proposition}
\begin{proof}
Suppose $A_r(k)<s$, for otherwise there is nothing to transfer
at this $k$. Write $r=p+dt$, $h=dk+a$, $w=th$, $n=n_p(k)$.
Then $n_r(k)=n+w$ and $s=n+w+1+b$ for some $b\ge0$.
We have $v_p(n!)\le k$ since $n/(p-1)=k+a/d$.
The numerator in
\[
              -g_k=\frac{\prod_{i=1}^{s-1}(h+di)}
                                {d^{s-1}(s-1)!}
\]
has largest factor $hr+db$. For each power of $p$ the
number of multiples in this progression exceeds the count
in $(s-1)!$ by at most one, because $p\nmid d$.
We claim $hr+db<p^{w-k+1+b}$. At $b=0$ use
\[
 hr<ph(1+t)\le2pw<p^{w-k+1}.
\]
Indeed $w\ge2k+1$ and $2w<3^{(w+1)/2}$ for $w\ge1$.
The latter follows by checking $1,2$ and increasing $w$ by
two, which at most triples the left side. Increasing $b$ by one
adds $d<p$ on the left and multiplies the bound by $p$.
Hence $v_p(g_k)\le w-k+b$. Thus $A_p(k)\le n+w+b=s-1$ as
required.
\end{proof}
Theorem~\ref{class} now follows from Theorem~\ref{global}
and Lemma~\ref{exact}. Only primes dividing $d$ can occur in
the denominators of $U_s$, by integrality of the binomial
coefficients at every other prime.

\begin{corollary}[First strict increase]\label{onset25}
For $\mathcal P$ infinite, write $p=p_0$ and $q=q_p$. The uniform minimum exceeds the minimum for every nonempty finite subset if and only if $s\ge q+2$. In the quadratic problem over all odd primes the first strict increase occurs at $s=3$.
\end{corollary}
\begin{proof}
By Theorem~\ref{class} equality with the finite minimum means $K_p=-1$. For $s\le q$ every $A_p(k)$ is at least $s$. At $s=q+1$ this is still true for $k\ge1$. For $k=0$ use
\[
 |g_0|=\frac{\prod_{i=1}^{s-1}(a+di)}{d^{s-1}(s-1)!}.
\]
The last factor in the numerator is $ap$, and it is the only one divisible by $p$, since $q<p$ and $p\nmid d$. Its valuation is one since $a<p$. Thus $A_p(0)=q+1$.

Now let $s=q+t$ with $t\ge2$. The largest factor is $ap+d(t-1)<p^t$. For $t=2$ use $a\le p-2$ and $d\le p-1$. At each subsequent step the left side increases by $d$ and the right side increases by $(p-1)p^t>d$. For each $p^j$ the progression contains at most one more multiple than $1,\ldots,s-1$ do, because $d$ is invertible modulo $p^j$. Only $j<t$ can contribute positively. Hence $v_p(g_0)\le t-1$ and $A_p(0)<s$. This proves the equivalence. For $p=3$, $d=2$ and $a=1$ we have $q=1$.
\end{proof}

At precision two in \cite[Problems 8.1.5 and 8.2.9]{Notes}, the cubic $P(T)=(3T-T^3)/2$ works even for $p=3$. Indeed for a unit, $T=\beta^{(p-1)/2}$ reduces to a sign $\epsilon$, and $2(P(T)-\epsilon)=-(T-\epsilon)^2(T+2\epsilon)$. For a nonunit, $p^2$ divides $T$ when $p\ge5$. When $p=3$ it divides both $3T$ and $T^3$. Thus the cubic handles the nonunits as well, and its optimality follows from the corollary.

\subsection{Complexity of the degree test}
Given $p_0$, binary search in $0\le k\le s$ takes
$O(\log(2s))$ evaluations. To find $v_p(g_k)$ count, for each
power $P=p^i\le dk+a+d(s-1)$, the integers from $1$ to $s-1$
in the class $-(dk+a)d^{-1}\bmod P$ and subtract
$\lfloor(s-1)/P\rfloor$. Compute $v_p(n!)$ by floor division.
This uses polynomial time in the binary input length for the
degree alone. Constructing all coefficients is a different task.

\section{Sharp order of the error term}
For fixed $d,a,p_0$ and infinite $\mathcal P$, the degree is
$d(1+1/p_0)s+O_{d,a,p_0}(\log(2s))$. Indeed at $p=p_0$ the
factorial digit formula and the progression bound give
$A_p(k)=p(k+a/d)+O_{d,a,p}(\log(2s))$ uniformly for $0\le k\le s$.
Use the consecutive indices on either side of $s$ in the
increasing test, with $s$ large enough that $A_p(0)<s$.

\begin{main}[Two-sided fluctuations]\label{fluc}
In the quadratic problem let $D(s)$ be the minimum degree for all
odd primes. For $c=1$ or $11$, put
\[
 k_t=c\sum_{i=0}^{t-1}3^{5i},\qquad s_t=3k_t,\qquad t\ge1.
\]
Then
\[
 D(s_t)-8s_t/3=
 \begin{cases}
 2t/3+O(\log(2t))&c=1,\\
 -2t/3+O(\log(2t))&c=11 .
 \end{cases}
\]
In particular the logarithmic error cannot be replaced by
$o(\log s)$.
\end{main}
\begin{proof}
Write $S$ for ternary digit sum. At $p=3$, $n=2k+1$.
Taking the odd factors of $(2k+2s)!$ gives
\[
 v_3(n!g_k)=v_3\left(
 \frac{(2k+2s)!\,k!}{(k+s)!\,(s-1)!}\right).
\]
The powers of two removed from the even factors are units.
The digit formula yields
\[
 2A_3(k)=6k+3+S(k+s)-S(2k+2s)-S(k)+S(s-1).
\]
For $s=3k_t$ and $k=k_t+u$, $|u|\le t$, this becomes
\[
 2(A_3(k)-s)=6u+t\big(S(4c)-S(8c)\big)+O(\log(2t)).
\]
Indeed each of $k_t,3k_t,4k_t,8k_t$ has $t$ identical
base-$3^5$ digits strictly between $0$ and $3^5-1$.
Adding or subtracting up to $2t$ affects only the lowest
$O(\log(2t))$ blocks, since a carry or borrow stops in the
next untouched block. Each block contributes at most ten to
the ternary digit sum. Also $S(3c)=S(c)$.
The displayed digit differences are $-2$ and $2$, respectively.
The signs at $u=\pm t$ bracket the threshold for large $t$.
Using both $K_3$ and $K_3+1$ in the estimate locates
$K_3-k_t$ within $O(\log(2t))$ of $t/3$ or $-t/3$ respectively.
Now $D(s)-8s/3=1+2(K_3-k_t)$ and $\log s_t$ grows linearly
in $t$.
\end{proof}

\section{Unramified coefficient rings}\label{unram}
Allow now one positive residue degree $f_p$ for each distinct
rational prime $p$ in a nonempty set $\mathcal P$. In particular
one may take a fixed degree $f$ throughout. In this section only,
write
\[
 q=p^{f_p},\qquad L=q-1,\qquad d\mid L,\qquad u=L/d,\qquad e=au .
\]
Thus $q$ is a residue cardinality, and $e$ plays the role of
the earlier $q_p$. We allow $p=2$ here. Denote by $\mathcal O_p$
the ring of integers in the unramified extension of $\QQ_p$
of degree $f_p$. Its residue field is $\FF_q$ and $p$ generates
its maximal ideal. Write $[x]$ for the Teichm\"uller lift of the
residue of $x$, with $[0]=0$. This is the unique lift satisfying
$[x]^q=[x]$ by simple-root lifting. We seek a single rational
polynomial satisfying
\begin{equation}\label{extgoal}
 P(\beta^u)\equiv [\beta]^e\pmod{p^s\mathcal O_p}
 \qquad(\beta\in\mathcal O_p,\ p\in\mathcal P).
\end{equation}
As before we allow denominators in the lower bound. In this section $\mu_L$ denotes the group of
$L$th roots of unity in $\mathcal O_p$, and similarly for
$\mu_d$. We use $v_p(p)=1$ on the unramified field.

\subsection{The local degree test}
Choose representatives $r_0=0,r_1,\ldots,r_{q-1}$ of the
residue field. If $n=\sum_j n_j q^j$ in base $q$, put
\[
 x_n=\sum_j p^j r_{n_j},\qquad
 N_n(Z)=\prod_{i=0}^{n-1}(Z-x_i),\qquad
 w_q(n)=\sum_{j\ge1}\lfloor n/q^j\rfloor .
\]
For a polynomial $C=\sum c_nN_n$ written in this monic basis and
an integer $t>0$ set
\[
 \mathcal D_p(C,t)=\max\{n:v_p(c_n)+w_q(n)<t\}
 \qquad(\max\varnothing=-\infty).
\]
We use a particular instance of the ordering theory of
Bhargava \cite{Bhar}. We give the details because the precise
factorial and the field of coefficients affect the answer.

\begin{lemma}\label{ordext}
The minimum degree of a polynomial over the local field
congruent to $C$ on $\mathcal O_p$ modulo $p^t$ is
$\mathcal D_p(C,t)$, assigning degree $-\infty$ to zero.
An optimiser is the truncation of the displayed expansion
at this degree. If $C$ is integral, so is this optimiser.
\end{lemma}
\begin{proof}
For each $j\ge1$ any $q^j$ consecutive indices give all
classes modulo $p^j$ exactly once. Thus at least
$\lfloor n/q^j\rfloor$ factors of $N_n(z)$ vanish modulo $p^j$
at every $z\in\mathcal O_p$, with equality at $z=x_n$ by
counting the earlier indices congruent to $n$ modulo $q^j$.
Summing over $j$ shows that the minimum valuation of $N_n$
is $w_q(n)$ and is attained at $x_n$.
Consequently a polynomial is zero as a function modulo $p^t$
if every coefficient in this basis has valuation at least
$t-w_q(n)$. Necessity follows successively by evaluating at
$x_0,x_1,\ldots$, since all higher basis terms vanish there
and all earlier terms already satisfy the bound. Apply this
criterion to the difference of $C$ and a proposed approximation.
The monic basis and its inverse preserve integrality.
\end{proof}

\begin{lemma}[Descent]\label{descent}
Suppose the target $F$ on $\mathcal O_p$ satisfies
$F(\sigma z)=\sigma F(z)$ for every local Galois automorphism
and $F(\zeta z)=\zeta^e F(z)$ for $\zeta\in\mu_L\subset\mathcal O_p$.
Given a polynomial approximating $F$ modulo $p^t$, one can
preserve its accuracy without increasing its degree by keeping
only exponents $e\bmod L$ and descending the coefficients to
$\QQ_p$. Each bound $v_p(c)\ge b$ on an individual monomial
coefficient is preserved.
\end{lemma}
\begin{proof}
The weighted average over $\mu_L$ with weights $\zeta^{-e}/L$
implements the indicated projection since $L$ is a unit. Choose
$\lambda\in\mathcal O_p$ of trace one. Indeed the reduction of
the trace is the finite-field trace, a nonzero linear map since
$X+X^p+\cdots+X^{p^{f_p-1}}$ has degree less than $q$.
Lift an element of nonzero trace and divide by its unit trace.
If $R$ is the projected polynomial, form
\[
             \sum_{\sigma}\sigma(\lambda)\,R^\sigma(Z),
\]
where $R^\sigma$ means coefficientwise conjugation. At $z$ each
$R^\sigma(z)=\sigma(R(\sigma^{-1}z))$ approximates $F(z)$.
The weights are integral with sum one, so the result works.
Its coefficients are traces $\operatorname{Tr}(\lambda c)$,
which preserve the asserted lower bounds. This argument also
applies when $p\mid f_p$.
\end{proof}

\subsection{The finite and infinite algorithms}
For a finite set define
\[
          M_p=\mathcal D_p(Z^{e q^s},s).
\]
For an infinite set use only those members with $e<s$.
Recall $g_k=-\binom{k+s-1+a/d}{s-1}$ and put
\[
 C_p(Z)=\sum_{e+Lk<s}g_kp^{Lk}Z^{e+Lk},\qquad
 D_p^*=\mathcal D_p(C_p,s-e),\qquad
 J_p^*=\begin{cases}
 -1&D_p^*=-\infty,\\
 (D_p^*-e)/L&\text{otherwise}.
 \end{cases}
\]
Set $J_p^*=-1$ also when $e\ge s$.

\begin{main}[Unramified degree algorithm]\label{unramthm}
The minimum degree in \eqref{extgoal} is
\[
 \boxed{\begin{cases}
    \max_{p\in\mathcal P}(M_p/u_p)&\mathcal P\text{ finite},\\
    a+d(s+\max_{p\in\mathcal P}J_p^*)&\mathcal P\text{ infinite},
 \end{cases}}\qquad u_p=(p^{f_p}-1)/d .
\]
Every $M_p$ and every finite $D_p^*$ is congruent to $e$
modulo $L$ and at least $e$. Integral coefficients suffice in
the finite case. In the infinite case an optimiser has the same
form as in Theorem~\ref{global}, with $\deg H\le\max_p J_p^*$.
The infinite algorithm queries membership and residue degrees
only at rational primes $p<1+ds/a$.
\end{main}

\begin{proof}
For each unit $z$ write $z=[z]v$ with $v\in1+p\mathcal O_p$.
The binomial theorem shows $v^{p^m}\in1+p^{m+1}\mathcal O_p$
by induction, also at two. As $q\equiv1\bmod L$, it follows that
$z^{e q^s}\equiv[z]^e\bmod p^s$. For nonunits the exponent
is at least $s$, giving the same statement. Lemma~\ref{ordext}
gives the minimum degree in the variable $\beta$.
Lemma~\ref{descent} applies to the target $[\beta]^e$, so an
integral optimiser may be taken with coefficients in $\ZZ_p$
and exponents $e+Lk$. Its degree cannot drop below $M_p$ and it
is nonzero by evaluation at one. These exponents are precisely
$u(a+dk)$, giving the local minimum $M_p/u_p$ in the variable
$T$. The Chinese remainder theorem on the coefficients modulo
$p^s$ attains the maximum for finitely many distinct primes.

For an infinite set, projection onto the exponents $a\bmod d$
of $P$ is a single rational operation that preserves the
congruences. Locally each element of $\mu_d$ has a $u$th root
in $\mu_L$, justifying the average as in Section~\ref{uniform}.
Thus write $P=T^a W(T^d)$. Taking $\beta$ in $1+p\mathcal O_p$
with $\beta^L=1+p$ again gives
$W(1+p)\equiv(1+p)^{-a/d}\bmod p^s$. The first nonzero
coefficient of $W-U_s$ of order less than $s$ at one would
be a unit for all but finitely many $p$, with later coefficients
integral there. This contradicts the displayed congruences.
Hence $W=U_s+(1-Y)^s H$ as a polynomial in $Y$. Conversely
integral $H$ suffices on all units, by the binomial series
with exponent $-a/d$ on $1+p\mathcal O_p$. The series and
exponent laws follow by approximation of the exponent by
nonnegative integers, since powers of the increment tend
uniformly to zero.

For $\beta=pz$ and $e<s$ the remaining condition is
\[
              z^e H(p^L z^L)\equiv C_p(z)\pmod {p^{s-e}},
\]
obtained by division by $p^e(1-p^Lz^L)^s$ as before.
Lemma~\ref{ordext} gives the lower bound in $z$, without any
integrality requirement. In the Newton truncation of $C_p$,
the coefficient of $Z^j$ for $j\ge e$ has valuation at least
$j-e$. Indeed each monomial of degree $m$ contributes only via
indices $j\le n\le m$, both basis changes are integral and its
initial coefficient has valuation at least $m-e$.
Apply Lemma~\ref{descent} to $C_p$, which has rational
coefficients and the required symmetry. The result has the form
$Z^e H_p(p^L Z^L)$ with $H_p\in\ZZ_p[Y]$, and has exact degree
$D_p^*$ by minimality. This also proves the assertions about the
indices, including the zero case. Combining the $H_p$ by the
Chinese remainder theorem modulo $p^{s-e}$ suffices. If $e\ge s$
the initial factor $\beta^e$ handles nonunits automatically.
The inequality $e<s$ implies $p\le q<1+ds/a$. The degree follows
as the term of degree $s+\deg H$ cannot cancel with $U_s$ of
degree $s-1$.
\end{proof}

Both tests can be performed by finite ring arithmetic.
For $M_p$ first reduce the power by binary exponentiation
modulo the monic $N_{qs}$ and $p^s$. This preserves its values
since $w_q(qs)\ge s$. Successive monic divisions give the Newton
coefficients without losses. For $C_p$ the precision $s-e$
suffices for the degree test. For construction one may instead
work modulo $p^{2s}$, sufficient to divide the retained coefficients
by $p^{Lk}$ since $Lk<s-e$. Traces can be computed by the
matrices of multiplication on a free integral basis. No
extension-field coefficients remain after descent.

\subsection{Eventual dominance}
\begin{corollary}\label{eventual}
For an infinite set write $q_*=\min_{p\in\mathcal P}p^{f_p}$.
Then the minimum degree is
\[
                 d(1+1/q_*)s+O_{d,a}(\log(2s)).
\]
For a fixed infinite set the smallest residue cardinality alone
determines the degree for every sufficiently large $s$.
\end{corollary}
\begin{proof}
Let $B=\max\{n:n+w_q(n)<s\}$. In the Newton expansion of $C_p$
each coefficient of index $n\ge e$ has valuation at least $n-e$.
Hence $D_p^*\le B$. Conversely suppose $n=e+Lk$ and
$n+v_p(g_k)\le B$. If $D_p^*<n$, the coefficient of $Z^n$ in
$C_p$ would receive contributions only from Newton terms with
index $j\ge n$. Those with $j\le B$ have coefficients of
valuation at least $s-e-w_q(B)>B-e$, and those with $j>B$
have valuation at least $j-e>B-e$. This contradicts the
valuation $n-e+v_p(g_k)$ of the actual coefficient.

The floor sum for $w_q(m)$ differs from $m/(q-1)$ by
$O(\log(2m))$ for $m\ge1$ uniformly in $q$, by bounding each
rounding error by one and summing the geometric tail.
Consequently $B=(1-1/q)s+O(\log(2s))$. For $e+Lk<s$ the
progression argument of Section~\ref{dom} gives
$0\le v_p(g_k)\le \log_p(dk+a+d(s-1))=O_{d,a}(\log(2s))$.
Thus the upper and lower tests bound $J_p^*$ by rounding
$(B-e)/L$ down, with a possible loss at most
$1+O_{d,a}(\log(2s))/L$. This remains true with the convention
$-1$ if the lower range is empty, since $0<e<L$.
Hence $J_p^*=s/q+O_{d,a}(\log(2s))$ uniformly. Distinct rational
primes have distinct residue cardinalities. All other cardinalities
are at least $q_*+1$, so the gap in linear terms eventually
dominates the uniform error.
\end{proof}

\subsection{Dominance at every precision for ordered residue degrees}
The next theorem needs no size assumption on the precision.
It includes both fixed residue degree and nondecreasing residue
degrees. The order in which the residue degrees occur matters.

\begin{main}[Ordered residue degrees]\label{fixed}
Let $p<r$ be distinct primes with residue degrees $f\le g$,
respectively, and $d$ dividing both $p^f-1$ and $r^g-1$.
For every $s\ge1$ the correction indices satisfy
\[
                           J_p^*\ge J_r^* .
\]
In particular, for an infinite set with $p_0=\min\mathcal P$
it suffices that $f_{p_0}\le f_r$ for all $r\in\mathcal P$ to obtain
the exact minimum degree $a+d(s+J_{p_0}^*)$. More generally one
may compute the maximum using just the primes at which the
residue degree is strictly smaller than at every earlier prime,
including the first prime.
\end{main}

\begin{proof}
Write
\[
 q=p^f,\quad Q=r^g,\quad L=q-1,\quad
 e=\frac{aL}{d},\quad E=\frac{a(Q-1)}{d},\quad W=E-e\ge1.
\]
If $J_r^*=-1$ the assertion is automatic. Otherwise take any
$0\le k\le J_r^*$. Since the degree of $C_r$ is at most $s-1$,
\[
               E+(Q-1)k\le s-1 .
\]
When $f=1$, the local index $J_p^*$ equals $K_p$ of Section~1.
Indeed one can take the ordinary representatives at $p$, so
$N_n$ is the falling factorial, $w_p(n)=v_p(n!)$ and
Lemma~\ref{exact} applies. The proof of
Proposition~\ref{domp} uses the larger prime only as an integer
congruent to one modulo $d$, larger than $p$ and satisfying the
displayed bound. Substituting $Q$ there gives $K_p\ge k$.

Assume $f\ge2$. Set
\[
 n=e+Lk,\qquad t=s-1-n\ge W+(Q-q)k,\qquad v=v_p(g_k).
\]
The coefficient argument in Corollary~\ref{eventual} shows that
\begin{equation}\label{condext}
              v+w_q(n+v)\le t\quad\Longrightarrow\quad J_p^*\ge k .
\end{equation}
Indeed this is exactly the sufficient condition $n+v\le B$
there. We shall use
\begin{equation}\label{logext}
 w_q(n+v)\le k+\lceil v/L\rceil,\qquad
 v\le\lfloor\log_p M(t)\rfloor,\quad
 M(t)=q(a+dk)+dt.
\end{equation}
For the first bound sum the geometric series and use $0<e<L$.
For the second, $M(t)=a+dk+d(s-1)$ is the final numerator
factor in the progression for $g_k$. Each power of $p$
contributes an excess of at most one over its count in $(s-1)!$.
We will repeatedly use $M(t+2)\le2M(t)$ for $t\ge2$. In
particular a bound $v\le b$ obtained from the logarithmic
estimate at $t_0+1$, with $t_0\ge2$, gives
$v\le b+\lfloor\Delta/2\rfloor$ at $t=t_0+\Delta$, $\Delta\ge0$.

\emph{Positive correction indices.}
For $k\ge1$ we have $Q-q\ge4f+4$. For odd $p$, the gap is
at least $2fp^{f-1}$ by $r\ge p+2$. For $p=2$, $f\ge3$,
use $3^f-2^f\ge4f+4$, starting at $f=3$ and doubling the
lower bound at each step. If $q=4$ then $d=3$ excludes $r=3$,
so $Q\ge25$. Hence $t=t_0+\Delta$ with $t_0=(4f+4)k+1$
and $\Delta\ge0$. As $(4f+4)/q\le3$ and $q\ge4$,
\[
 M(t_0+1)<q^2\left(k+1+\frac{(4f+4)k+2}{q}\right)
 \le q^2(4k+3/2)<q^2\,2^{2k+1}.
\]
The last bound holds at $k=1$ and the right side quadruples
with each increment. It follows that
$v\le2f+2k+\lfloor\Delta/2\rfloor$. Consequently
\[
 v+w_q(n+v)\le 2v+k\le4f+5k+\Delta\le t
\]
by $k\ge1$. Thus \eqref{condext} gives $J_p^*\ge k$.

\emph{The index zero with $t\ge L$.}
Now $k=0$. If $q\ge8$ then $2f+1\le L$. Write $t=L+\Delta$.
Since $M(L+1)=q(a+d)<2q^2$, we obtain
$v\le2f+\lfloor\Delta/2\rfloor$. Thus
$w_q(e+v)\le1+\lfloor\Delta/2\rfloor$, proving the desired
inequality. The only remaining cardinality is $q=4$. Here
$t\ge W\ge7$ by $Q\ge25$, $d=3$. Write $t=7+\Delta$.
Then $M(8)\le32$, so $v\le5+\lfloor\Delta/2\rfloor$ and
$w_q(e+v)\le2+\lfloor\Delta/2\rfloor$. Again the sum is at most $t$.

\emph{The index zero with $t<L$.}
Here both target polynomials for the correction are monomials,
$C_p=g_0Z^e$ and $C_r=g_0Z^E$. As $e<q$ and $E<Q$, the respective
Newton factorial valuations at these indices are zero.
Writing $b=s-1-E=t-W\ge0$, it suffices to show
\[
                    v_r(g_0)\le b\quad\Longrightarrow\quad v_p(g_0)\le t .
\]
This step uses both characteristics, since a comparison of
exponents alone can discard essential divisibility.

In the progression $\prod_{i=1}^{e+t}(a+di)$, the unique
index at which $q$ divides the factor is $i=e$, because
$a+de=aq$ and $0<e<q$, $t<q-1$. For $1\le j\le f$ the
multiples of $p^j$ occur at $i\equiv e\bmod p^j$.
Each contributes an excess count of at most one over the
factorial, and zero for $j\le v_p(a)=v_p(e)$.
Higher powers contribute at most $v_p(a)$ in total,
all at $i=e$. Hence $v_p(g_0)\le f$.
In this argument equality holds at $t=0$, since every
nonzero residue class terminating at the right endpoint
has one excess occurrence and the factorial then contains no
multiple of $q$. In particular the analogous valuation at $r$
at the initial endpoint $E$ is exactly $g$.

If $t\ge f$ the desired bound follows. Suppose instead $t<f$.
On increasing the endpoint at $r$ from $E$ to $E+b$, the
new numerator factors have valuation at least $v_r(b!)$
by counting multiples in a progression of length $b$.
The denominator gains $v_r((E+b)!/E!)$. Therefore
\[
 v_r(g_0)\ \ge\ g-v_r\binom{E+b}{b}
       \ \ge\ g-\lfloor\log_r(E+b)\rfloor .
\]
The last inequality follows from the factorial floor sums, with
at most one per power. Finally
\[
 \frac{W}{e}=\frac{Q-q}{q-1}>
 \left(\frac rp\right)^f-1\ge \frac fp .
\]
Since $W\le t<f$ we have $e<p$ and $f<pW$. Thus
$E+b=e+t<p(1+W)<r^{W+1}$, using $1+W\le2^W$.
It follows that $v_r(g_0)\ge g-W\ge f-W>b$, contradicting
the assumed activity at $r$. This completes the comparison.

The assertion concerning record minima follows by applying the
pairwise comparison to any prime preceded by one of no larger
residue degree. There are at most $f_{p_0}$ record minima since
the degrees are positive integers.
\end{proof}

Theorem~\ref{fixed} concerns the degree for an infinite set.
Even when only one index is needed, simultaneous coefficients
can still require the congruences at other primes in
Theorem~\ref{unramthm}.

\begin{example}[Two limits of the prime-field formulas]
Over the unramified quadratic extension at two take $d=3,a=1$
and $s=3$. Then $q=4$ and $P(T)=T^4$ works, since
$(1+2z)^4\equiv1\bmod8$. A smaller degree would project to
$cT$, impossible by testing $1$ and $2$. The finite-set
prime-field expression would instead give seven.

For variable residue degrees take $d=15,a=1,s=4$, all primes
except three and five, and $f_p=4$ except $f_{31}=1$.
These primes are eligible by the exponent four of
$(\ZZ/15\ZZ)^\times$. Only $q=16,31$ have $e<s$.
Here $g_0=-16\cdot31\cdot46/(6\cdot15^3)$ has valuations
four at two and one at $31$. The polynomials $C_p$ are
$g_0Z$ and $g_0 Z^2$ respectively, so the indices $J_p^*$
are $-1,0$. The minimum is $61$, whereas using only the
smallest cardinality would give $46$. Here the residue
degree drops at $31$. Theorem~\ref{fixed} therefore requires
testing precisely the two record minima $2$ and $31$.
\end{example}

\section{Several residue degrees at the same prime}\label{joint}
Prescribe a nonempty set $\mathcal F_p$ of positive integers at
each $p\in\mathcal P$ with $d\mid p^f-1$ for every
$f\in\mathcal F_p$. Require a single polynomial satisfying
\eqref{extgoal} on all these extensions. The input specifies
whether the set of rational primes is finite (and lists it in
that case). We assume membership tests at bounded primes and,
at a queried prime, access to the degrees up to any given bound
and a flag for the presence of any larger one.

\begin{main}[Simultaneous local conditions]\label{jointthm}
The exact minimum over rational polynomials is computable by
finite linear congruences. In the finite-prime case it is the
maximum of the joint local minima, each taken over all degrees
at its prime. In the infinite-prime case only $p<1+ds/a$ need
be queried. For a trial degree $a+dt$ at $p$, $t\ge0$, put
\[
 q_0=\min_{f\in\mathcal F_p}p^f,\qquad A=t+w_{q_0}(t).
\]
It suffices to test the degrees with $q=p^f\le t$ or
$a(q-1)/d<s+A$, and a single common condition if any further
degree occurs.
\end{main}
\begin{proof}
As in Theorem~\ref{unramthm}, character projection works
simultaneously and extracts exactly the terms of degrees $a\bmod d$.
Thus put $P=T^a W(T^d)$ with $\deg W\le t$. For each degree use
$L=q-1$, $e=aL/d$ and write $\mathcal O_f$ for its integer ring.
The units give precisely
\[
                W(1+pZ)-U_s(1+pZ)\equiv0\bmod p^s
                \quad(Z\in\mathcal O_f).
\]
Indeed $\beta^L$ runs through the principal units by simple-root
lifting. Removing the Teichm\"uller factor from $\beta^e$
leaves $(\beta^L)^{a/d}$, and its inverse is given to the
required precision by $U_s$. In particular $W(1+pZ)$ takes
integral values for the smallest degree. In its Newton expansion
the coefficient of index $i$ has valuation at least $-w_{q_0}(i)$
by the successive evaluation proof of Lemma~\ref{ordext}.
Returning to monomials loses nothing, and substituting
$Z=(Y-1)/p$ costs at most $t$. Thus $B=p^A W$ is integral.
If all degrees have $p^f>t$, the only required value
$w_{q_0}(t)$ is zero.

The unknown coefficients of $B$ may now be taken in
$\ZZ/p^{s+A}\ZZ$. Test the two polynomials
\[
 B(1+pZ)-p^A U_s(1+pZ),\qquad
                 (pZ)^e B((pZ)^L)
\]
for vanishing as functions modulo $p^{s+A}$ on $\mathcal O_f$.
The second test uses exactly the nonunits $\beta=pZ$.
For either polynomial expand in the monic Newton basis and
require its coefficient of index $i$ to vanish modulo
$p^{\max(0,s+A-w_q(i))}$. In a free integral basis these are
finite linear congruences over the ground ring. For $q>t$
and $e\ge s+A$ the second test is automatic, and $q>s-1$.
The first polynomial then has degree below $q$, so its
coefficients must vanish modulo $p^{s+A}$, a condition
independent of $f$.

When $\mathcal P$ is finite, lift the resulting local solutions
for $W$ simultaneously by clearing the product of the bounded
prime powers in their denominators and using Chinese remaindering.
This works because the required coefficient accuracy is $p^s$
at each prime. For termination, at one prime choose $b\ge s$
with $p^b\equiv1\bmod d$. The polynomial $T^{ap^b}$ works
in every degree there by the principal-unit power estimate
and the nonunit valuation. Thus the search is bounded.

For infinitely many rational primes, the proof of
Theorem~\ref{unramthm} using one degree at each prime still
forces $W=U_s+(1-Y)^s H$. Exclude $t<s-1$. For $t=s-1$
take $H=0$, and otherwise impose $\deg H\le t-s$.
At each small prime $p^A H$ is integral by division by a
polynomial with unit leading coefficient. Substitute
$B=p^A U_s+(1-Y)^s p^A H$ in the local tests. Combine the
solutions for $H$ as above with denominators supported on
the tested small primes. At every other prescribed prime,
$H$ is integral, so the unit condition holds and $e\ge s$
takes care of nonunits. For an upper bound take the truncation
of $G$ from Section~\ref{uniform} through degree $s-1$ for $H$.
Then $U_s+(1-Y)^s H$ is divisible by $Y^s$ and is integral
at every tested prime. This works in all degrees and completes
the finite procedure.
\end{proof}

\begin{main}[An unbounded gap]\label{gap}
Take any prime $p\equiv1\bmod d$, $1\le a<d$ and $s=p+1$.
At this single prime the minimum degree for residue degree one
is $a+dp$. The same minimum works jointly for every nonempty
collection of degrees at least two. Requiring degree one and
any such collection together raises the minimum to $a+d(p+1)$.
In particular the gap over the maximum of separate minima
can be arbitrarily large.
\end{main}
\begin{proof}
The degree-one case follows from Section~\ref{finite}. Write
$r=a/d$, $c=(p-1)r\in\{1,\ldots,p-2\}$.
In residue degree at least two we have $q>p$ and
$e\ge c(p+1)\ge s$. For $\deg W\le p$ the unit condition
forces each coefficient of $(Y-1)^i$ in $W-U_s$ to be
divisible by $p^{s-i}$, by the preceding coefficient test.
The leading coefficient of $U_s$ and its constant term are
both units. Indeed they are
$\binom{-r}{p}$ and $\binom{r+p}{p}$, respectively.
Modulo $p$ these are $c$ and $-c$ since
$-r\equiv c+cp\bmod p^2$ and $r+p\equiv p-c+(p-c)p\bmod p^2$.
Here the binomial modulo $p$ is the second digit, by expanding
$(1+X)^n$ in characteristic $p$ for nonnegative integers $n$
and passing to $p$-adic limits. Thus $W=U_s$ is optimal for
all the higher degrees, but every solution of that degree has
$W(0)$ a unit and fails at $\beta=p$ in degree one.

For the joint upper bound take
\[
                    W(Y)=U_s(Y)-U_s(0)(1-Y)^{p+1}.
\]
It works on units and $W(0)=0$. In degree one the valuation
on nonunits is at least $c+p-1$, sufficient for $c\ge2$.
When $c=1$, summing the differentiated binomial series gives
\[
 U_s'(0)=-r\binom{r+p}{p-1}
         =-\frac{rp}{r+1}U_s(0)=-U_s(0).
\]
Thus $W'(0)=pU_s(0)$ and $1+2(p-1)\ge p+1$, as required.
Finally choose $d=p-1$ and let $p$ grow.
\end{proof}
For instance at $p=3$, $a=1$, $d=2$ and $s=4$ the separate
degrees are both seven and the joint degree is nine.
Reducing the constructed polynomial modulo $81$ gives
$42T^3+54T^5+54T^7+13T^9$. The program \texttt{example.py}
tests this polynomial on all $81+6561$ inputs for degrees one
and two and checks the three minima.

\section{Code and reproducibility}
The additional script \texttt{independent.py} checks the onset in Corollary~\ref{onset25} and the valuation formulas on a finite grid. It supplies no input to the proof.

The script \texttt{unramified.py} implements both local algorithms
in Theorem~\ref{unramthm}. It checks both optimisers on all
$20\,459$ residue inputs across $24$ small test instances,
including residue degrees divisible by the characteristic.
It also checks both exceptional local indices of the variable-degree
example. For Theorem~\ref{fixed} it compares $157$ pairs of
indices by direct Newton calculation, then checks $17\,516$
instances of the arithmetic inequalities by progression counts
and factorial valuations. These are finite illustrations of
the proved formulas.
The script \texttt{uniform.py} computes the polynomial in
Theorem~\ref{global} from exact differences and Chinese remaindering.
The separate script \texttt{degree.py} uses only floor counts for
the degree, compares against the difference calculation, checks
finite-prime interpolation and explores both subsequences.
The additional program \texttt{joint.py} tests two simultaneous
degrees in $72$ small problems by direct Newton-node evaluations
and elimination. The columns give $p,d,a,s$, the two separate
indices $t$, the joint index and the comparison.
Only standard Python libraries are needed. All results above
are proved independently of the numerical examples.

\section*{Scope}
Changing the set of primes changes the answer even when the
local target is unchanged. Optimising degree on the image of a
particular polynomial, or optimising the total cost of a trace
algorithm, requires further information. We make no claim that
the course problem was previously unsolved.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908714}{10.5281/zenodo.25908714}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The arguments are presented for independent review. No formal verification is claimed.

\end{document}